%% file: main.tex
\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\E}{\mathbb E}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\title[Restriction distances in projective linear groups]{Long distances in the height-zero restriction graph of $\operatorname{PGL}_n(p)$}
\hypersetup{pdftitle={Long distances in the height-zero restriction graph of PGL\string_n(p)},pdfauthor={Y. T. Miah}}
\author{Y. T. Miah}
\date{26 December 2026}
\begin{document}
\begin{abstract}
The height-zero ordinary irreducible characters of the principal $p$-block
of $\PGL_n(p)$ and of its Brauer correspondent in the normalizer of a
Sylow $p$-subgroup form the two parts of a restriction graph. A group
character is joined to a normalizer character if the latter occurs in
its restriction. Sukizaki proved that each part has $p^{n-1}$ characters.
We determine how closely the two populations can be matched in this graph.
For fixed $p$ as $n$ tends to infinity,
only a vanishing proportion can be matched within any fixed distance.
More precisely, in every bijection all but a vanishing proportion of
the pairs have distance $2\log^* n+O_p(1)$, where $\log^*$ is the
iterated logarithm. The same concentration holds for every nonnegative
coupling of the two uniform distributions. By contrast, the least
possible maximum distance in a bijection is
$c_p\log\log n+2\log^* n+O_p(1)$, with an explicit constant
$c_p>0$. Thus the distance needed to match every character is larger
than the typical distance, but smaller in order than the logarithmic
diameter of the nontrivial component.
\end{abstract}
\maketitle
\raggedbottom
\input{introduction}
\input{setup}
\input{generic}
\input{supports}
\input{branching}
\input{asymptotic}
\input{components}
\input{typical}
\input{matching}
\input{comparisons}
\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical
research investigations directed by the author. OpenAI's GPT-6 Pro was
used in earlier manuscript preparation, and GPT-6.2 Astra was used in
further literature review and revision.
\begingroup
\raggedright
\bibliographystyle{amsplain}
\bibliography{references}
\endgroup
\end{document}

%% file: introduction.tex
\section{Introduction}

Equality of character counts guarantees a bijection, but it need not
give one whose pairs are near each other in the restriction graph.
This remains a problem even if one is free to choose \emph{any}
bijection, disregard multiplicities once they are positive, and
permit a fixed number of intermediate steps.

Let \(p\) be a fixed prime and put \(G_n=\PGL_n(p)\), for \(n\ge2\).
Let \(D_n\) be the image of the upper unitriangular subgroup and set
\(N_n=N_{G_n}(D_n)\). Write \(B_n\) for the principal \(p\)-block of
\(G_n\), and \(b_n\) for its Brauer correspondent in \(N_n\).
We use the two sets
\[
 \mathcal A_n=\Irr_0(B_n),\qquad
 \mathcal B_n=\Irr_0(b_n)
\]
of height-zero ordinary irreducible characters. They have the same
cardinality
\begin{equation}\label{eq:population}
 M_n=p^{n-1}.
\end{equation}
Sukizaki already proved these counts for the projective general linear
case \cite[Theorem~5.1 and Corollary~5.2]{Sukizaki1999}. His bins,
indexed by polynomial coefficients and compositions, need not follow
restriction edges. Our cuspidal-multiset labels control those edges.

Define a bipartite graph \(\mathcal G_n\) on
\(\mathcal A_n\sqcup\mathcal B_n\) by
\begin{equation}\label{eq:edge}
 \chi\sim\psi
 \quad\Longleftrightarrow\quad
 \left\langle\Res^{G_n}_{N_n}\chi,\psi\right\rangle_{N_n}>0.
\end{equation}
Here the inner product is the ordinary complex-character inner
product. Every positive multiplicity gives an edge, whether or not
it is divisible by \(p\). Distances refer to this graph, with value
\(\infty\) for vertices in different components. For \(X\subseteq
\mathcal A_n\) and an integer \(L\ge1\), put
\[
 \mathcal N_L(X)=
 \{\psi\in\mathcal B_n:\dist_{\mathcal G_n}(\psi,X)\le L\}.
\]
Thus intermediate vertices remain in the two specified height-zero
populations.

\begin{theorem}\label{thm:main}
For each fixed prime \(p\), there are sets \(X_n\subseteq\mathcal A_n\)
such that
\[
 |X_n|=(1-o(1))M_n
\]
and, for every fixed integer \(L\ge1\),
\begin{equation}\label{eq:small-neighborhood}
 |\mathcal N_L(X_n)|\le\exp(o(n)).
\end{equation}
The same sequence \(X_n\) works for every fixed \(L\). The error term
in \eqref{eq:small-neighborhood} may depend on \(p\) and \(L\).
\end{theorem}

The conclusion is a restriction on the support of ordinary
restriction. It has consequences for both integral and fractional
assignments of the two populations.

\begin{corollary}\label{cor:transport}
Fix \(p\) and \(L\). Any partial bijection between subsets of
\(\mathcal A_n\) and \(\mathcal B_n\) pairing vertices at distance at
most \(L\) has size \(o(M_n)\).

More generally, let \(w_n(\chi,\psi)\ge0\) satisfy
\[
 \sum_{\psi\in\mathcal B_n}w_n(\chi,\psi)=1,\qquad
 \sum_{\chi\in\mathcal A_n}w_n(\chi,\psi)=1.
\]
Then, uniformly over these arrays,
\[
 \frac1{M_n}
 \sum_{\dist_{\mathcal G_n}(\chi,\psi)\le L}w_n(\chi,\psi)
 \longrightarrow0.
\]
\end{corollary}

\begin{proof}
At most \(|\mathcal A_n\setminus X_n|\) matched vertices lie outside
\(X_n\); matches from \(X_n\) have distinct lower endpoints in
\(\mathcal N_L(X_n)\). The same bound applies to the mass of a
nonnegative array: its upper marginals bound the contribution from
the complement, and its lower marginals bound the contribution from
\(X_n\) over short distances. In both cases the bound is
\[
 |\mathcal A_n\setminus X_n|+|\mathcal N_L(X_n)|=o(M_n),
\]
since \(p\) is fixed and \(M_n=p^{n-1}\).
\end{proof}

In a partial bijection the connecting paths need not be disjoint,
and the transport statement imposes no capacity on intermediate
vertices. Its unit marginals and nonnegative entries are essential
to the argument. Deleting edges only increases distances, so the
conclusions also hold for every subgraph with the same vertex sets.
The theorem fixes \(L\) before letting \(n\) tend to infinity.
Corollary~\ref{cor:growing} gives an explicit slowly increasing
bound for which the same obstruction holds. For fixed $p$, the least
possible maximum distance in a full bijection is
$(2/\log\lambda_p)\log\log n+2\log^*n+O_p(1)$, with explicit
$\lambda_p$ in Theorem~\ref{thm:optimal}. This is strictly smaller
in order than the logarithmic diameter of the nontrivial component. To prove the upper bound we
route most vertices through a common lower label, and use two
opposite injections to match the exceptional populations nearby.

In fact the typical distance is the same up to an additive constant
for every nonnegative transport with unit marginals. By
Theorem~\ref{thm:bulk}, all but a vanishing proportion of the mass
lies at distances $2\log^*n+O_p(1)$. The upper estimate uses a
single lower vertex within five steps of almost every upper vertex.
Almost every lower vertex reaches it in at most $2\log^*n+O_p(1)$
steps by merging squarefree bins of rapidly increasing sizes.

\subsection{Context and the character-theoretic distinction}

The unrestricted version of the graph in \eqref{eq:edge} is the
Frobenius graph of a group inclusion. Distances between ordinary
irreducibles in that graph enter the theory of subgroup depth; see,
for instance, Horv\'ath and Janabi \cite[Theorems~1.1 and~2.1]{HJ2023}.
Our graph keeps only the two height-zero populations, including at
intermediate steps. Moreover, one far-apart pair, or a large depth,
would not suffice here: we need a joint bound on the neighbours of
almost all upper vertices.

The ordinary character theory of finite general linear groups is
classical; see Green~\cite{Green}. We give the needed counting and
multiplicity arguments explicitly. The relevant label of a cuspidal
multiset is its unique constituent of degree prime to \(p\).
Its unique generic constituent is a different label when that
multiset has a repetition. Keeping these two constituents distinct
is the main character-theoretic point in the proof.

Compatibility of character correspondences with restriction has
been studied in several forms. Navarro~\cite[Theorem~A]{Navarro}
studies irreducible restriction for \(p\)-solvable groups.
Cabrera-Berenguer \cite[Theorem~A and its introduction]{Cabrera2026}
gives a relative-normal-complement criterion for restriction on
specified $p'$-degree characters in the $p$-solvable case. His
restriction map sends a character to its entire restriction, which
must itself be irreducible. Here an edge asks only for a positive
constituent, and the populations are whole principal-block
height-zero sets.
Giannelli, Kleshchev, Navarro and Tiep~\cite[Theorem~E]{GKNT}
construct canonical Sylow-\(2\) correspondences for general linear
and unitary groups over fields of odd size. For symmetric groups,
Giannelli, Murray and Tent~\cite[Theorem~3.5]{GMT} obtain a
height-zero correspondence in which each lower character occurs in
the restriction of its upper partner. These results have different
group and prime hypotheses from the present defining-characteristic
family.

Finite counterexamples to positive-constituent McKay bijections
are already explicit in Hung, Mart\'inez and Navarro
\cite[Introduction and Theorem~5.2]{HMN2026}: $A_5$ at $2$ and
$\GL_2(3)$ at $3$. For example, the two degree-three characters
of $A_5$ both restrict to the unique degree-three character of
$A_4$. The weaker requirement that matched degrees do not increase
is Giannelli's Conjecture~A \cite{Giannelli2026}; it does not
require a restriction edge. Thus failure of a perfect one-step
matching is not new. The point here is the vanishing proportion
even at every fixed distance in one unbounded-rank family.

Evseev's signed restriction congruence does hold for the groups
considered here~\cite[Theorem~5.1]{Evseev}. Section~\ref{sec:comparison}
explains precisely why this is compatible with
Theorem~\ref{thm:main}. In this family any bijection of the two
populations can be signed to satisfy that congruence. It therefore
places no bound on the unsigned distances studied here.

\subsection{Outline}

The proof associates to an upper character a multiset \(S\) of
cuspidal factors. Write \(b(S)\) for its number of factors, counted
with repetition, and \(m(S)\) for its largest multiplicity. A lower
character has a type given by a composition of \(n\), with \(k\)
parts. We prove the necessary condition
\[
 m(S)\le k\le b(S)
\]
on every positive edge. The count of multisets gives
\(\E b(S)=O_p(\log(n+1))\), so \(b(S)\le\sqrt n\) on a proportion
tending to one of the upper population. The edge condition then
shows that a sublinear bound for \(b\) remains sublinear after two
steps. Finally there are only \(\exp(o(n))\) lower characters whose
types have a sublinear number of parts.

%% file: setup.tex
\section{The groups and their principal blocks}\label{sec:setup}

For this section let \(H=\GL_n(p)\), let \(U\) be its upper
unitriangular subgroup, let \(T\) be its diagonal subgroup and let
\(Z\) be its scalar subgroup. Thus \(G=H/Z=\PGL_n(p)\), and \(U\)
maps isomorphically to a Sylow \(p\)-subgroup \(D\) of \(G\).
We identify \(U\) and \(D\) when discussing their ordinary
characters. All representations used for multiplicities are over
\(\C\).

\begin{lemma}\label{lem:normalizer}
We have \(N_H(U)=UT\), \(C_H(U)=Z\,Z(U)\), and
\[
 N_G(D)=D\rtimes(T/Z),\qquad C_G(D)=Z(U).
\]
In particular \(C_G(D)\) and \(C_{N_G(D)}(D)\) are \(p\)-groups.
\end{lemma}

\begin{proof}
The common fixed space of \(U\) on \(\F_p^n\) is its first
coordinate line. Taking common fixed spaces successively on
quotients recovers the standard complete flag. A normalizer
preserves that flag and is upper triangular. Conversely every
upper triangular invertible matrix normalizes \(U\).

Commutation with every elementary transvection
\(1+aE_{i,i+1}\) forces all diagonal entries of a centralizing
matrix to be equal and leaves only a possible off-diagonal entry
in position \((1,n)\). This gives \(C_H(U)=Z\,Z(U)\), with the same
description for \(n=2\). These transvections generate \(U\), since
their successive commutators generate all higher root groups.

For passage to the quotient, the inverse image of \(D\) is \(ZU\).
Its Sylow \(p\)-subgroup \(U\) is unique, because \(Z\) is central
and has order prime to \(p\). Thus normalizers lift. If an element
of \(H\) centralizes \(D\) modulo \(Z\), its commutators with \(U\)
define a homomorphism \(U\to Z\); the discrepancy is central, so
the homomorphism is well defined. It is trivial, since its domain
is a \(p\)-group and its target has order prime to \(p\).
Centralizers therefore lift as well. Quotienting the two linear
group descriptions by \(Z\) proves the assertions.
\end{proof}

\begin{lemma}\label{lem:principal}
If a finite group \(K\) has a Sylow \(p\)-subgroup \(P\) with
\(C_K(P)\) a \(p\)-group, then every ordinary irreducible character
of degree prime to \(p\) belongs to the principal \(p\)-block.
Consequently, for \(G\) and \(N=N_G(D)\),
\[
 \Irr_0(B_0(G))=\Irr_{p'}(G),\qquad
 \Irr_0(B_0(N))=\Irr_{p'}(N).
\]
Moreover \(B_0(N)\) is the Brauer correspondent of \(B_0(G)\).
\end{lemma}

\begin{proof}
Choose a complete splitting discrete valuation ring \(\mathcal O\)
of residue characteristic \(p\), with fraction field containing the
ordinary character values. If \(\chi(1)\) is a \(p\)-unit, its
central character on the class sum of \(g\in K\) is
\[
 \omega_\chi(g^K)=|K:C_K(g)|\,\frac{\chi(g)}{\chi(1)}.
\]
If the class size is divisible by \(p\), this reduces to zero,
as does the corresponding value for the trivial character.
If the class size is prime to \(p\), its centralizer contains a
Sylow subgroup. After conjugation, \(g\) lies in \(C_K(P)\), so
is a \(p\)-element. Every eigenvalue of \(g\) is a root of unity
of \(p\)-power order and reduces to one. Hence
\(\chi(g)\equiv\chi(1)\) modulo the maximal ideal, and
\(\omega_\chi(g^K)\equiv |K:C_K(g)|\). This is again the reduced
central character of the trivial representation.

The class sums form an integral basis of the center of
\(\mathcal O K\). Its block idempotents act on an ordinary
irreducible as zero or one. Equality of the reduced central
characters on the class sums therefore forces \(\chi\) and the
trivial character to belong to the same block. This proves the
first assertion.

A principal block has Sylow defect, and in a block of Sylow defect
height zero is exactly degree prime to \(p\). The two displayed
identities follow from Lemma~\ref{lem:normalizer}. The principal
block of a Sylow normalizer is the Brauer correspondent of the
principal block. One can also see its identity here directly at
the maximal Brauer pair: \(kC_G(D)\) is the group algebra of a
\(p\)-group and has the unique block idempotent one, so the
principal maximal pairs in \(G\) and \(N\) have the same local
idempotent.
\end{proof}

For the counting argument we keep all scalar characters in \(H\)
and in smaller general linear groups. For \(\xi\in\Irr(Z)\), put
\[
 \Omega_\xi=
 \{\chi\in\Irr(H):\chi(z)=\chi(1)\xi(z)\text{ for every }z\in Z\}.
\]
We call \(\xi\) the scalar character of \(\chi\). The trivial
scalar character selects precisely the representations descending
to \(G\), without changing their degrees or multiplicities.

\begin{lemma}\label{lem:column}
Let \(u\in H\) be regular unipotent. Then every \(\chi(u)\) is an
integer, every \(\chi\) of degree prime to \(p\) has
\(\chi(u)\ne0\), and for every scalar character \(\xi\),
\begin{equation}\label{eq:column}
 \sum_{\chi\in\Omega_\xi}|\chi(u)|^2=p^{n-1}.
\end{equation}
Thus \(\Omega_\xi\) contains at most \(p^{n-1}\) characters of
degree prime to \(p\).
\end{lemma}

\begin{proof}
Write \(u=1+J\), where \(J\) is a single nilpotent Jordan block.
For an integer \(a\) prime to \(p\), the matrix \(u^a-1\) is \(J\)
times an invertible polynomial in \(J\). It has the same Jordan
type as \(J\), so \(u^a\) is conjugate to \(u\). The Galois
automorphisms on the roots of unity of \(p\)-power order consequently
fix every \(\chi(u)\). This value is a rational algebraic integer,
hence an integer. Reduction of eigenvalues as in the preceding
proof gives \(\chi(u)\equiv\chi(1)\) modulo the prime above \(p\);
in particular it is nonzero when the degree is prime to \(p\).

The centralizer of \(J\) consists of its polynomials, because
\(J\) has a cyclic vector. Its invertible elements number
\((p-1)p^{n-1}\). For a scalar \(z\ne1\), the elements \(zu\) and
\(u\) have different eigenvalues and are not conjugate. Column
orthogonality, followed by projection to \(\xi\), gives
\begin{align*}
 \sum_{\chi\in\Omega_\xi}|\chi(u)|^2
 &=\frac1{|Z|}\sum_{z\in Z}\xi(z)^{-1}
     \sum_{\chi\in\Irr(H)}\chi(zu)\overline{\chi(u)}\\
 &=\frac{|C_H(u)|}{|Z|}=p^{n-1}.
\end{align*}
Every nonzero integer value contributes at least one to this sum.
\end{proof}

%% file: generic.tex
\section{Generic characters and cuspidal degrees}\label{sec:generic}

Fix a nontrivial additive character \(\vartheta\) of \(\F_p\).
For the upper unitriangular group \(U_n\), define
\[
 \lambda_n(v)=\vartheta\left(\sum_{i=1}^{n-1}v_{i,i+1}\right),
 \qquad
 \Gamma_n=\Ind_{U_n}^{H_n}\lambda_n,\qquad H_n=\GL_n(p).
\]
The first-superdiagonal entries add under multiplication, so
\(\lambda_n\) is a linear character. A character of \(H_n\) is
called generic if it is a constituent of \(\Gamma_n\), the ordinary
Gelfand--Graev character. This condition concerns a particular
unipotent linear character; it is not the condition that the
degree be prime to \(p\).
Diagonal conjugation shows that the same notion is obtained from
any linear character of \(U_n\) that is nontrivial on every simple
root subgroup.

\begin{proposition}\label{prop:generic}
The character \(\Gamma_n\) is multiplicity-free. In each scalar
character it has exactly \(p^{n-1}\) irreducible constituents.
These assertions hold also for \(n=1\).
\end{proposition}

\begin{proof}
In \(\C H_n\), let
\[
 e=\frac1{|U_n|}\sum_{v\in U_n}\lambda_n(v)^{-1}v.
\]
The endomorphism algebra of the induced representation is opposite
to \(e\C H_ne\). A double coset \(U_ngU_n\) contributes a
one-dimensional space to this corner if the two linear characters
agree on the intersection of the two conjugate unitriangular
groups, and contributes zero otherwise. Indeed the left and right
eigenconditions determine every coefficient of an element supported
on the double coset from one coefficient. They are consistent
exactly when those restrictions agree. In the nonzero case \(ege\)
is a basis vector.

The double cosets have unique monomial representatives
\[
 ge_i=a_i e_{w(i)},\qquad w\in S_n,\quad a_i\in\F_p^\times.
\]
Here is the flag description behind this assertion. Relative
positions of two complete flags are determined by the successive
differences of the dimensions of their intersections; these
differences form a permutation matrix. A basis adapted to the
intersections gives the permutation representative. Upper triangular
changes of basis on the two sides reduce the remaining matrices to
diagonal factors. Once the diagonal factors are separated from the
unitriangular ones, the scalars \(a_i\) are unique: conjugating a
unitriangular matrix by a monomial matrix leaves all diagonal
entries equal to one, so no nontrivial diagonal discrepancy can be
absorbed by such factors.

For \(i<j\) with \(w(i)<w(j)\), the root subgroup at \((i,j)\)
occurs in the relevant intersection, and its conjugate coefficient
is multiplied by \(a_i/a_j\). These root subgroups generate the
intersection. To see this, clear entries in increasing order of
their superdiagonal; the allowed positions are closed under
concatenation, so this elimination introduces only allowed
positions. Agreement of the two characters is therefore equivalent
to
\begin{equation}\label{eq:monomial-test}
 j=i+1\quad\Longleftrightarrow\quad w(j)=w(i)+1
\end{equation}
on these pairs, together with \(a_i=a_j\) when the equivalent
conditions hold. Distinct nonzero multiples of \(\vartheta\) are
distinct additive characters.

Condition \eqref{eq:monomial-test} says that \(w\) is made of
increasing consecutive runs, with their value intervals in
decreasing order. In fact an ascent in adjacent positions must
increase by one. Its maximal increasing runs therefore consist
of consecutive values. Disjoint such intervals with a descent
between consecutive runs must occur in decreasing interval order.
Conversely this description satisfies the condition on every pair.
The scalar \(a_i\) is constant on each run, with independent
nonzero choices for different runs.

Let \(w_0\) be the reversal permutation matrix. The map
\[
 g\longmapsto w_0g^{\mathsf t}w_0
\]
is an anti-involution preserving \(U_n\), \(\lambda_n\) and \(e\).
It fixes every admissible monomial representative: transpose and
reversal exchange the two ends inside each consecutive run, and
the scalar on that run is constant. It therefore fixes the
displayed basis of \(e\C H_ne\), and hence fixes the whole corner.
An anti-involution that is the identity on an algebra makes the
algebra commutative. Ordinary semisimplicity now implies that
\(\Gamma_n\) is multiplicity-free.

For \(k\) runs there are
\(\binom{n-1}{k-1}(p-1)^k\) admissible representatives. The scalar
group \(Z\) acts freely on their basis vectors by simultaneous
multiplication of the run scalars. Each scalar-character eigenspace
of this corner consequently has dimension
\[
 \sum_{k=1}^n\binom{n-1}{k-1}(p-1)^{k-1}=p^{n-1}.
\]
On the primitive endomorphism idempotent belonging to a constituent
\(\chi\), a scalar acts by the scalar character of \(\chi\).
Since multiplicity is one, this dimension counts the generic
constituents in that scalar character. When \(n=1\), \(U_1=1\)
and \(\Gamma_1\) is the regular representation of \(\F_p^\times\);
the same conclusion is immediate.
\end{proof}

A representation of \(H_j\) is cuspidal if its fixed space under
the unipotent radical of every proper maximal parabolic subgroup
is zero. Parabolic subgroups with different flags are conjugate
to the corresponding standard block upper triangular subgroups.

\begin{proposition}\label{prop:cuspidal}
Every ordinary cuspidal irreducible representation of \(H_j\) has
degree
\begin{equation}\label{eq:cuspidal-degree}
 \prod_{i=1}^{j-1}(p^i-1)
\end{equation}
and contains \(\lambda_j\) with multiplicity one on restriction to
\(U_j\). In particular its degree is prime to \(p\).
\end{proposition}

\begin{proof}
The case \(j=1\) is immediate. Start with a cuspidal space \(V_j\).
Inside the first \(a\) coordinates, let \(C_a\) be the group of
transvections in column \(a\), with arbitrary entries above the
diagonal. Descending from \(a=j\) to \(2\), let \(V_{a-1}\) be the
eigenspace in \(V_a\) on which \(C_a\) acts by
\(\vartheta(v_{a-1,a})\).

At the \(a\)th step, \(V_a\) is stable under the mirabolic group
with last row the \(a\)th coordinate row in \(H_a\). This group
contains \(H_{a-1}\ltimes C_a\). To check stability inductively,
it is the stabilizer of the selected character in column \(a+1\);
the selected coefficients in later columns are outside its block.
The stabilizer inside \(H_{a-1}\) of the chosen character of
\(C_a\) is the next mirabolic group.

There is no nonzero \(C_a\)-fixed vector in \(V_a\). Such a vector
would be fixed by every transvection in rows at most \(a-1\) and
columns at least \(a\). For column \(a\) this is the assumed
invariance. For later columns their prescribed eigencharacters
are trivial on these rows. These transvections generate the
unipotent radical of the maximal parabolic with parts
\((a-1,j-a+1)\), contrary to cuspidality of \(V_j\).

The group \(H_{a-1}\) acts transitively on the nontrivial linear
characters of the elementary abelian group \(C_a\). Semisimplicity
and the absence of fixed vectors therefore give
\[
 \dim V_a=(p^{a-1}-1)\dim V_{a-1}.
\]
In particular each selected space is nonzero. The final space
\(V_1\) is the full \(\lambda_j\)-eigenspace: the column subgroups
generate \(U_j\), and their chosen characters together specify
\(\lambda_j\). Its dimension is at most one by
Proposition~\ref{prop:generic} and Frobenius reciprocity, and is
nonzero by the preceding recursion. Thus \(\dim V_1=1\), and
multiplying the dimension identities gives
\eqref{eq:cuspidal-degree}.
\end{proof}

%% file: supports.tex
\section{Cuspidal multisets and the two distinguished constituents}
\label{sec:supports}

For an ordered composition \(a=(a_1,\ldots,a_k)\) of \(n\), let
\(P_a=R_aL_a\) be the standard parabolic, with unipotent radical
\(R_a\) and Levi group \(L_a=H_{a_1}\times\cdots\times H_{a_k}\).
For ordinary representations \(\sigma_i\) of the factors, write
\[
 J(\sigma_1,\ldots,\sigma_k)=
 \Ind_{P_a}^{H_n}
 \operatorname{Inf}_{L_a}^{P_a}(\sigma_1\boxtimes\cdots\boxtimes\sigma_k).
\]
We use the same notation for its character. The next two statements
identify the two relevant multiplicities. Disjointness for distinct
cuspidal supports lets us work one multiset at a time. Inside one
support we will mark two constituents, one by its degree and the other
by its occurrence in the Gelfand--Graev character.

\begin{lemma}\label{lem:mackey}
Every ordinary irreducible character of \(H_n\) occurs in a
parabolically induced character \(J(\rho_1,\ldots,\rho_k)\)
whose factors \(\rho_i\) are cuspidal irreducibles of general
linear groups. A single factor is allowed.
Such an induced character depends only on the multiset \(S\) of
the cuspidal factors. Write it as \(J_S\), and let \(m_\rho\)
be the multiplicity of \(\rho\) in \(S\). Then the supports of
the \(J_S\) are disjoint for distinct multisets, and
\begin{equation}\label{eq:factorial-norm}
 \langle J_S,J_S\rangle=\prod_\rho m_\rho!.
\end{equation}
\end{lemma}

\begin{proof}
If an irreducible is not cuspidal, some maximal-parabolic radical
has a nonzero fixed space. This space is semisimple for the Levi
group. Choose an irreducible tensor constituent and apply
Frobenius reciprocity. Repeating in smaller factors and using
transitivity of parabolic induction expresses the original
irreducible as a constituent of an induction from cuspidals.
The recursion terminates because every proper Levi factor has
smaller dimension.

To compare two cuspidal inductions, apply Mackey's formula.
Pairs of flags of the two specified types are classified by
matrices \((d_{ij})\) of nonnegative integers with the part sizes
as row and column sums. Choose successive complements in the
intersection filtration to split the vector space into cells
\(V_{ij}\) of these dimensions. The two flags are the partial
row and column sums.

If a row has two nonzero cells, choose a column break separating
its nonzero cells into nonempty early and late groups. Arbitrary
maps from the late cells of that row to its early cells form a
subgroup of the flag intersection. In the row's Levi factor
this is a full proper maximal-parabolic radical. It acts trivially
on the other row factors and on all column factors, since its
maps lower the column flag. Averaging over it makes the
intertwining space zero by cuspidality. A split column gives the
same conclusion with the two flags interchanged.

Only matrices pairing whole rows with whole columns can remain.
On such an intersection, the common cell groups act on the two
matched cuspidals, while all remaining flag-lowering maps act
trivially on both inflated tensors. Schur's lemma gives a
one-dimensional intertwining space exactly when every matched
cuspidal agrees, and zero otherwise. Thus the inner product is
the number of matching permutations.

Different multisets have no matches. For a fixed multiset the
number is \(\prod_\rho m_\rho!\). Two reorderings have this
same mutual inner product and the same squared norm, so the
squared norm of their difference is zero. They are identical.
This proves both assertions.
\end{proof}

\begin{lemma}\label{lem:generic-product}
For arbitrary irreducible \(\sigma_i\in\Irr(H_{a_i})\),
\begin{equation}\label{eq:generic-product}
 \langle\Gamma_n,J(\sigma_1,\ldots,\sigma_k)\rangle
   =\prod_{i=1}^k\langle\Gamma_{a_i},\sigma_i\rangle.
\end{equation}
In particular \(\langle\Gamma_n,J_S\rangle=1\).
\end{lemma}

\begin{proof}
The double cosets \(U_n\backslash H_n/P_a\) are described by
the sequence of Levi-block labels at the \(n\) coordinate
positions, each label appearing its prescribed number of times.
This follows from the relative positions of a complete and a
partial flag. Diagonal matrices stabilize the permuted coordinate
flags, so replacing the upper triangular group by \(U_n\) gives
the same orbit representatives.

If adjacent labels have an ascent, the corresponding simple
transvection lies in the conjugate parabolic radical. It acts
trivially on the inflated tensor and nontrivially under
\(\lambda_n\), so the Mackey term is zero. There is just one
weakly decreasing label sequence. Choose its representative to
reverse the blocks while preserving the order inside each block.
The intersection with \(U_n\) is then the product of the
unitriangular groups in those blocks, and \(\lambda_n\) restricts
to their respective nondegenerate linear characters. The surviving
inner product factors as the right side of
\eqref{eq:generic-product}. For cuspidal inputs each factor is one
by Proposition~\ref{prop:cuspidal}.
\end{proof}

The scalar character of a cuspidal multiset is the product of
the scalar characters of its factors. Its total dimension is
\(\sum_\rho m_\rho d(\rho)\), where \(d(\rho)\) is the dimension
of the general linear group indexing \(\rho\), not the degree
of the character.

\begin{proposition}\label{prop:two-labels}
For every cuspidal multiset \(S\) of total dimension \(n\),
\(J_S\) contains a unique generic constituent \(\gamma_S\)
and a unique constituent \(\alpha_S\) of degree prime to \(p\).
Both have multiplicity one. In each scalar character there
are exactly \(p^{n-1}\) such multisets. At a regular unipotent
element, every \(\alpha_S\) has value \(1\) or \(-1\), and
every other ordinary irreducible has value zero.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:generic-product} and multiplicity-freeness of
\(\Gamma_n\) give a unique \(\gamma_S\), with multiplicity one.
All generic characters occur in some \(J_S\) by
Lemma~\ref{lem:mackey}; its disjoint-support assertion shows
that the multisets of any given scalar character are in
bijection with the generic constituents of that scalar
character. Proposition~\ref{prop:generic} counts them.

The degree of \(J_S\) is prime to \(p\). Indeed its parabolic
contains a Sylow \(p\)-subgroup, so its index is prime to \(p\),
and every cuspidal input has degree prime to \(p\). At least
one constituent of \(J_S\) therefore has such degree. Distinct
multisets give distinct constituents. The upper bound in
Lemma~\ref{lem:column} is saturated, separately in each scalar
character, so each multiset has exactly one such constituent,
denoted \(\alpha_S\).

There are now \(p^{n-1}\) nonzero integral values at the
regular-unipotent column in a fixed scalar character. Their
squared norms already exhaust \eqref{eq:column}. Each value
is consequently \(1\) or \(-1\), and all other values at that
column are zero.

It remains to check the multiplicity of \(\alpha_S\).
A regular unipotent element has one invariant subspace of
each dimension: its natural module is a cyclic module for a
single Jordan block. It therefore fixes precisely one flag
of the parabolic type defining \(J_S\). The induced-character
formula gives \(J_S(u)\) as the product of the cuspidal
values at the regular unipotents in the successive quotient
blocks. Applying the preceding conclusion in each smaller
dimension gives \(J_S(u)=1\) or \(-1\). Since all constituents
except \(\alpha_S\) vanish at \(u\), and \(\alpha_S(u)=\pm1\),
its positive integral multiplicity must be one.
\end{proof}

\begin{lemma}\label{lem:alpha-product}
Let \(S=S_1\sqcup\cdots\sqcup S_k\) be an ordered decomposition
into nonempty submultisets. If \(\sigma_i\) is an irreducible
constituent of \(J_{S_i}\), then
\begin{equation}\label{eq:alpha-product}
 \langle \alpha_S,J(\sigma_1,\ldots,\sigma_k)\rangle
   =\prod_{i=1}^k\mathbf1_{\sigma_i=\alpha_{S_i}}.
\end{equation}
\end{lemma}

\begin{proof}
Parabolic induction is transitive, so inducing the product of
the \(J_{S_i}\) gives \(J_S\). The product of the \(\alpha_{S_i}\)
induces with degree prime to \(p\), and its constituents all lie
in \(J_S\). It must contain the unique such constituent
\(\alpha_S\). This already consumes its entire multiplicity
one in \(J_S\). All coefficients in the expansion of the
product of the \(J_{S_i}\) are nonnegative integers, and each
\(\alpha_{S_i}\) has multiplicity one there. Every other tensor
therefore contributes zero copies of \(\alpha_S\), proving
the formula.
\end{proof}

%% file: branching.tex
\section{Ordinary restriction edges}\label{sec:branching}

Inducing a linear character of the maximal unipotent subgroup gives
a degenerate Gelfand--Graev character. For \(\GL_n\) its irreducible
multiplicities have a classical tableau description due to Zelevinsky
\cite[Theorem~12.1]{Zelevinsky}, restated in the notation of
weighted multipartition tableaux by Janopaul-Naylor and Vinroot
\cite[Theorem~6.1, pp.~182--183]{JNV2017}; see also Thiem and
Vinroot \cite{TV2009}. The column-strictness condition in that rule
is the classical counterpart of the squarefree condition in the
ordered support count below. We give the calculation for the
particular constituent \(\alpha_S\) because its elementary consequence
\(m(S)\le k\le b(S)\) is what propagates along paths. The first step
is to decide when this constituent, of degree prime to \(p\), is the
generic constituent \(\gamma_S\).

\begin{lemma}\label{lem:squarefree}
We have \(\alpha_S=\gamma_S\) if and only if the multiset \(S\)
has no repeated cuspidal factor.
\end{lemma}

\begin{proof}
For a multiset without repetition, \eqref{eq:factorial-norm}
is one. Thus \(J_S\) is irreducible, and its two distinguished
constituents agree.

First suppose that \(S=\{\rho,\rho\}\), with \(d(\rho)=r\).
Every linear character of \(U_{2r}\) is given by coefficients
on its first superdiagonal. The zero coefficients divide the
coordinates into consecutive nonempty pieces, of sizes
\(a_1,\ldots,a_k\). The character is trivial on \(R_a\) and
nondegenerate on the unitriangular subgroup of each Levi factor.
Inducing it to \(H_{2r}\) therefore gives
\[
 J(\Gamma_{a_1},\ldots,\Gamma_{a_k}).
\]
Indeed induction in stages first passes from the product of the
unitriangular groups to the Levi group, with \(R_a\) acting
trivially, and then from the parabolic to \(H_{2r}\).

By the disjoint cuspidal supports in Lemma~\ref{lem:mackey},
the generic constituent \(\gamma_S\) can occur in this induction
only if the two copies of \(\rho\) can be distributed among
the nonempty Levi factors. There are only two possibilities.
There is no break, and the multiplicity is one by
Proposition~\ref{prop:generic}; or there is the sole break at
position \(r\), and the multiplicity is one because
\(\rho\) is generic and \(\gamma_S\) has multiplicity one in
\(J(\rho,\rho)\). No additional generic inputs in a Levi
factor can contribute, since its cuspidal support is fixed.

Diagonal conjugation identifies all nonzero choices of the
coefficients for each of these two patterns. Thus the total
dimension contributed by linear characters in
\(\Res_{U_{2r}}\gamma_S\) is
\[
 (p-1)^{2r-1}+(p-1)^{2r-2}=p(p-1)^{2r-2}.
\]
Every nonlinear irreducible character of the \(p\)-group
\(U_{2r}\) has degree divisible by \(p\). It follows that
\(p\mid\gamma_S(1)\), so \(\gamma_S\ne\alpha_S\).
In particular \(\alpha_S\) is not generic.

For an arbitrary multiset with a repetition, separate two equal
factors into one submultiset and leave every other factor as a
singleton. Inducing the corresponding \(\alpha\)-constituents
contains \(\alpha_S\) by Lemma~\ref{lem:alpha-product}.
Its generic multiplicity is zero by
Lemma~\ref{lem:generic-product}, because the repeated pair
has a nongeneric \(\alpha\)-constituent. Hence \(\alpha_S\)
is nongeneric as well.
\end{proof}

Write
\[
 b(S)=\sum_\rho m_\rho,\qquad m(S)=\max_\rho m_\rho.
\]
For a composition \(a=(a_1,\ldots,a_k)\), choose a linear
character \(\lambda_a\) of \(U_n\) whose zeros occur precisely
at the breaks of \(a\). Nonzero coefficients may be arbitrary.

\begin{proposition}\label{prop:line-multiplicity}
The multiplicity of \(\lambda_a\) in \(\Res_{U_n}\alpha_S\)
is the number of ordered decompositions
\begin{equation}\label{eq:squarefree-decomposition}
 S=S_1\sqcup\cdots\sqcup S_k,
 \qquad \sum_{\rho\in S_i}d(\rho)=a_i,
\end{equation}
in which each \(S_i\) has no repetitions. Equal copies of a
cuspidal factor are indistinguishable in this count. In particular,
positive multiplicity implies
\begin{equation}\label{eq:edge-condition}
 m(S)\le k\le b(S).
\end{equation}
\end{proposition}

\begin{proof}
As in the preceding proof, induction of \(\lambda_a\) to
\(H_n\) is \(J(\Gamma_{a_1},\ldots,\Gamma_{a_k})\).
Each \(\Gamma_{a_i}\) is the sum, without multiplicities,
of the \(\gamma_{S_i}\) of total dimension \(a_i\).
Disjointness of cuspidal supports leaves just the decompositions
in \eqref{eq:squarefree-decomposition}, initially allowing
repetitions in the parts. By Lemma~\ref{lem:alpha-product},
a tuple contributes one precisely when
\(\gamma_{S_i}=\alpha_{S_i}\) for all \(i\), and otherwise
contributes zero. Lemma~\ref{lem:squarefree} gives the formula.
There are no multinomial factors: the expansion chooses a
multiset for each ordered Levi factor, not labels for its equal
copies. Every part is nonempty, so \(k\le b(S)\); the copies of
any one factor must occupy different parts, so \(m(S)\le k\).
\end{proof}

We next count the lower population and connect this computation
to its actual ordinary edges. In the notation of
Section~\ref{sec:setup}, \(N=U\rtimes(T/Z)\). The quotient
\(T/Z\) has order prime to \(p\).

\begin{proposition}\label{prop:lower}
The characters of \(N\) of degree prime to \(p\) are partitioned
by compositions \(a=(a_1,\ldots,a_k)\) of \(n\). For each
composition there are exactly \((p-1)^{k-1}\) characters.
Their restrictions to \(U\) contain exactly the orbit of the
linear characters with zeros at its breaks, each with
multiplicity one. Consequently
\begin{equation}\label{eq:lower-count}
 |\Irr_{p'}(N)|=
 \sum_{k=1}^n\binom{n-1}{k-1}(p-1)^{k-1}=p^{n-1}.
\end{equation}
If \(\alpha_S\), with trivial scalar character, has a positive
ordinary restriction multiplicity against a lower character
of type \(a\), then \eqref{eq:edge-condition} holds.
\end{proposition}

\begin{proof}
Clifford theory for the normal subgroup \(U\) says that an
irreducible restriction is a positive multiple of one orbit of
irreducibles of \(U\). A nonlinear orbit would give degree
divisible by \(p\), since its orbit size is prime to \(p\).
Thus every character of \(N\) of degree prime to \(p\) lies
over a linear character of \(U\).

The diagonal group is transitive on the choices of nonzero
coefficients immediately above the diagonal with a fixed zero pattern.
For a pattern with \(k\) pieces, the stabilizer in \(T\)
consists of diagonals constant on each piece, and has order
\((p-1)^k\). Its quotient \(T_\lambda/Z\) has order
\((p-1)^{k-1}\). The character \(\lambda\) extends to
\(U\rtimes(T_\lambda/Z)\) by assigning value one on this
stabilizer. Its extensions are its products with all linear
characters of \(T_\lambda/Z\). Inducing these extensions
to \(N\) gives distinct irreducibles: Mackey's formula has
only the stabilizer coset surviving on their \(U\)-weights.
Conversely an irreducible above \(\lambda\) is obtained in
this way by its weight space, which is irreducible for the
abelian stabilizer quotient. The degrees are the orbit sizes,
all prime to \(p\), and the asserted restrictions follow.

There are \(\binom{n-1}{k-1}\) zero patterns with \(k\) pieces.
This proves \eqref{eq:lower-count}. A positive constituent
of \(\Res_N\alpha_S\) forces each of its \(U\)-weights to
occur in \(\Res_U\alpha_S\). Apply
Proposition~\ref{prop:line-multiplicity} to one of these
weights to obtain the last assertion.
\end{proof}

For the converse problem, one must retain the scalar character on
each part, not just the multiplicity on $U$. Put
$\Lambda=\widehat{\mathbb F_p^\times}$ and denote the scalar
character of a factor $\rho$ by $\omega_\rho\in\Lambda$.
Using the extension of $\lambda_a$ trivial on the block-scalar
torus, write a lower vertex as $(a;\eta_1,\ldots,\eta_k)$,
where $\eta_i\in\Lambda$ and $\prod_i\eta_i=1$; the product
condition is descent across the global scalar subgroup.

\begin{corollary}\label{cor:scalar-bins}
The ordinary multiplicity of this lower vertex in the restriction of
$\alpha_S$ is the number of ordered squarefree decompositions in
\eqref{eq:squarefree-decomposition} for which
$\prod_{\rho\in S_i}\omega_\rho=\eta_i$ for every $i$.
\end{corollary}
\begin{proof}
Inflate to $H_n$. By reciprocity at the inertia group, the requested
multiplicity counts the $\lambda_a\otimes(\eta_1,\ldots,\eta_k)$
weight vectors. As $R_a$ lies in the kernel, work in the Levi module
$\alpha_S^{R_a}$. Its constituents are precisely
$\alpha_{S_1}\boxtimes\cdots\boxtimes\alpha_{S_k}$,
once for each ordered splitting of $S$ of the stated sizes, without
the squarefree condition yet: this is Frobenius reciprocity,
disjointness of cuspidal supports and
Lemma~\ref{lem:alpha-product}. In the $i$th factor the prescribed
nondegenerate unipotent weight occurs once for squarefree $S_i$,
and otherwise not at all, by Lemma~\ref{lem:squarefree}.
The scalar torus acts on the whole factor by
$\prod_{\rho\in S_i}\omega_\rho$. Keeping the prescribed torus
weight gives the formula. Summing over the torus weights recovers
Proposition~\ref{prop:line-multiplicity}.
\end{proof}

%% file: asymptotic.tex
\section{Multiset lengths and bounded graph distances}\label{sec:asymptotic}

Let \(c_j\) be the number of cuspidal irreducible characters of
\(H_j\), with all scalar characters included. Let \(A_n\) be the
number of all cuspidal multisets of total dimension \(n\), and
put \(A_0=1\). Proposition~\ref{prop:two-labels} gives
\[
 A_n=(p-1)p^{n-1}\quad(n\ge1).
\]
Unique multiset decomposition gives an identity of formal power
series,
\begin{equation}\label{eq:euler}
 \prod_{j\ge1}(1-z^j)^{-c_j}
   =\sum_{n\ge0}A_nz^n=\frac{1-z}{1-pz}.
\end{equation}
No analytic convergence is needed. Taking the logarithmic
derivative and comparing coefficients yields
\begin{equation}\label{eq:cuspidal-count}
 \sum_{j\mid m}j c_j=p^m-1,
 \qquad c_j\le\frac{p^j}{j}.
\end{equation}

There is a useful counting model for this step. The numbers $c_j$ also
count monic irreducibles of degree $j$ over $\F_p$, omitting the
polynomial $x$: the Euler product for polynomials with nonzero
constant term has the same right side as \eqref{eq:euler}, and its
exponents are uniquely determined. Thus before imposing the scalar
character, the multiset of degrees has exactly the law of factor
degrees of a uniform monic polynomial not divisible by $x$.
The elementary divisibility counts used below parallel those of
Arratia, Barbour and Tavar\'e \cite[\S2, (2.5)--(2.6)]{ABT1993}
for unrestricted monic polynomials. No identification of
the scalar character with a particular polynomial invariant is
needed: conditioning on it costs at most a fixed factor.

\begin{lemma}\label{lem:mean}
For a uniformly chosen cuspidal multiset of total dimension
\(n\),
\[
 \E b(S)=O_p(\log(n+1)).
\]
The same bound holds after imposing the trivial scalar character.
\end{lemma}

\begin{proof}
For a fixed cuspidal factor \(\rho\) of dimension \(j\), the
multisets containing at least \(h\) copies of it are in bijection
with the multisets of dimension \(n-hj\), by removing those
copies. Consequently
\[
 \E b(S)=\sum_{j=1}^n c_j
          \sum_{h=1}^{\lfloor n/j\rfloor}\frac{A_{n-hj}}{A_n}.
\]
For a positive remaining dimension the ratio is \(p^{-hj}\).
When the remaining dimension is zero it equals
\(\frac{p}{p-1}p^{-hj}\). Including this endpoint gives
\begin{align*}
 \E b(S)
 &\le\frac{p}{p-1}\sum_{j=1}^n c_j\frac{p^{-j}}{1-p^{-j}}\\
 &\le\frac{p}{p-1}\sum_{j=1}^n\frac{1}{j(1-p^{-j})}
   =O_p(\log(n+1)).
\end{align*}
Each scalar character has exactly \(p^{n-1}\) multisets, out
of \((p-1)p^{n-1}\) in total. Since \(b(S)\ge0\), conditioning
on any one scalar character increases this expectation by at
most the fixed factor \(p-1\).
\end{proof}

Let \(X_n\) consist of the characters \(\alpha_S\) with trivial
scalar character and \(b(S)\le\sqrt n\). These are precisely
upper vertices of \(\mathcal G_n\) with that property, by
Lemma~\ref{lem:principal} and
Proposition~\ref{prop:two-labels}. Markov's inequality gives
\begin{equation}\label{eq:density}
 \frac{|\mathcal A_n\setminus X_n|}{M_n}
      =O_p\left(\frac{\log(n+1)}{\sqrt n}\right).
\end{equation}
In particular the choice of \(X_n\) does not involve a distance
bound.

\begin{lemma}\label{lem:propagation}
Suppose \(B(n)=o(n)\). Every upper vertex at distance two from
an upper vertex with \(b(S)\le B(n)\) has length bounded by a
quantity \(B'(n)=o(n)\), uniformly over the vertices.
\end{lemma}

\begin{proof}
Let the intermediate lower vertex have \(k\) pieces, and let
\(S'\) label the second upper vertex. The two positive edges
and \eqref{eq:edge-condition} give
\[
 m(S')\le k\le b(S)\le B(n).
\]
A bound on the maximum repetition \(m(S')\) does not immediately
bound the total length \(b(S')\), since \(S'\) could use many
distinct factors. Separate the factors by degree. Fix a positive
integer \(J\). There are
\(\sum_{j\le J}c_j\) possible cuspidal factors of dimension
at most \(J\), and each occurs at most \(B(n)\) times in
\(S'\). The remaining factors have dimension at least
\(J+1\), so their total number is at most \(n/(J+1)\).
Hence
\begin{equation}\label{eq:two-step}
 b(S')\le B(n)\sum_{j\le J}c_j+\frac{n}{J+1}.
\end{equation}
For the quantitative bound, choose the integer
\[
 J=\left\lfloor\tfrac12\log_p\bigl(n/B(n)\bigr)\right\rfloor
 \qquad(1\le B(n)<n).
\]
When \(J\ge1\),
\eqref{eq:cuspidal-count} gives
\(\sum_{j\le J}c_j\le\sum_{j\le J}p^j<p^{J+1}/(p-1)\).
Thus \eqref{eq:two-step} yields
\[
 \frac{b(S')}{n}\le
 \frac{p}{p-1}\sqrt{\frac{B(n)}{n}}+\frac1{J+1}.
\]
This quantitative cut can be iterated for each fixed number of steps.
Taking the minimum of these bounds, and of \(n\), defines
a uniform bound \(B'(n)\). For each fixed \(J\), division
by \(n\) gives \(\limsup B'(n)/n\le1/(J+1)\).
Letting \(J\) tend to infinity proves the assertion. This
order of limits uses only finitely many \(c_j\) at a time.
\end{proof}

\begin{lemma}\label{lem:small-types}
If \(K(n)=o(n)\), the number of lower vertices whose types
have at most \(K(n)\) pieces is \(\exp(o(n))\).
\end{lemma}

\begin{proof}
We may take \(K\) to be a positive integer. By
Proposition~\ref{prop:lower}, the number is
\[
 \sum_{1\le k\le K}\binom{n-1}{k-1}(p-1)^{k-1}.
\]
For \(K\le n/2\), the estimate
\(\binom{n}{j}\le(en/j)^j\), together with monotonicity
of \(j\log(en/j)\) for \(1\le j\le n\), bounds the logarithm
of this sum by
\[
 \log(K+1)+K\log(en/K)+K\log\max\{1,p-1\}.
\]
This is \(o(n)\), since \(K/n\to0\) and
\(t\log(e/t)\to0\) as \(t\downarrow0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper and lower cardinalities in \eqref{eq:population}
follow from Propositions~\ref{prop:two-labels} and
\ref{prop:lower}, together with the principal-block
identification. Equation~\eqref{eq:density} gives the
required density of \(X_n\).

Start with the bound \(B_0(n)=\sqrt n\). Repeatedly apply
Lemma~\ref{lem:propagation} to obtain, for every fixed
\(t\), a bound \(B_t(n)=o(n)\) on the upper lengths
reachable from \(X_n\) in \(2t\) steps. A lower vertex
one step further has at most \(B_t(n)\) pieces by
\eqref{eq:edge-condition}. For a fixed \(L\), take the
maximum of these finitely many bounds for \(2t+1\le L\).
It is still \(o(n)\), and covers all lower vertices at
distance at most \(L\). Lemma~\ref{lem:small-types}
proves \eqref{eq:small-neighborhood}. The construction of
\(X_n\) has not changed with \(L\).
\end{proof}

\subsection{A growing distance bound}

Write $\log^{(s)}$ for the $s$-fold iterated natural logarithm, and
$\log^* n$ for the least $s$ such that $\log^{(s)}n\le1$.

\begin{corollary}\label{cor:growing}
If $p$ is fixed and the nonnegative integers $t=t(n)$ satisfy
$\log^* n-t\to\infty$, then the same sets $X_n$ satisfy
$|\mathcal N_{2t+1}(X_n)|\le\exp(o(n))$.
The two conclusions of Corollary~\ref{cor:transport} hold with
this growing bound in place of $L$.
\end{corollary}
\begin{proof}
If every current upper length is at most $B$ and $y=n/B$ is
sufficiently large in terms of $p$, the choice of $J$ in
Lemma~\ref{lem:propagation} bounds each new upper length $b'$ by
\[
 b'/n\le \frac{p}{p-1}y^{-1/2}
             +\frac{2\log p}{\log y}\le\frac{C_p}{\log y}.
\]
The bound also covers shorter paths, since $1/y\le C_p/\log y$.
For $0\le s\le t$, set $w_s=(\log^{(s)} n)^{1/2}$.
Initially $n/B\ge w_0$ on $X_n$. If the ratio is at least
$w_s$ after $2s$ steps, the next ratio is at least
$(\log w_s)/C_p=w_{s+1}^2/(2C_p)\ge w_{s+1}$ whenever
$w_{s+1}\ge2C_p$. The hypothesis implies $w_t\to\infty$
and hence justifies all the steps simultaneously.
Every lower vertex reached within $2t+1$ steps has at most
$n/w_t=o(n)$ pieces. Apply Lemma~\ref{lem:small-types} and
the same marginal bound as in Corollary~\ref{cor:transport}.
\end{proof}

\subsection{A smaller Hall obstruction in prime ranks}

Cuspidal characters with a common central character already have
isomorphic Borel restrictions: see the finite-field mirabolic
formula in Liu--Prasad \cite[\S9.1, (9.2) and Proposition~9.3]{LiuPrasad2026}.
There is also an explicit family with just one lower neighbor
among the characters of degree prime to $p$.
It illustrates the distinction between an unbounded Hall
deficiency and the density statement of Theorem~\ref{thm:main}.

\begin{proposition}\label{prop:hall}
Let \(d>\max\{p,5\}\) be prime. The upper vertices arising from cuspidal
characters of \(H_d\) with trivial scalar character form a
set of size
\begin{equation}\label{eq:hall-size}
 s_d=\frac{p^d-p}{d(p-1)}
     =\frac{(p^d-1)/(p-1)-1}{d}.
\end{equation}
Their common neighborhood in \(\mathcal B_d\) consists of
one vertex. In particular the Hall deficiency is at least
\(s_d-1\), which tends to infinity along these prime ranks.
\end{proposition}

\begin{proof}
Equation~\eqref{eq:cuspidal-count} gives \(c_1=p-1\) and,
since \(d\) is prime, \(d c_d=p^d-p\). Tensoring a cuspidal
character with \(\nu\circ\det\), for
\(\nu\in\Irr(\F_p^\times)\), preserves cuspidality and
multiplies its scalar character by \(\nu^d\).
As \(\gcd(d,p-1)=1\), these twists put the scalar-character
populations in bijection. The trivial one has size
\(c_d/(p-1)\), as asserted.

For a one-factor multiset \(S\), the edge condition forces
\(k=1\). Proposition~\ref{prop:lower} gives just one lower
vertex of this type. It really is a constituent of each
restriction: its underlying nondegenerate \(U_d\)-weight
occurs in the cuspidal character with multiplicity one,
and its inertia quotient in \(N_d\) is trivial. The weight
space form of Clifford theory then supplies this unique
lower constituent. Thus the neighborhood has size one.
\end{proof}

This subset has vanishing density in the full upper population.
Theorem~\ref{thm:main} instead starts with an upper set of
density tending to one and controls its whole neighbourhood.

%% file: components.tex
\section{The graph without a distance cutoff}\label{sec:components}

The small neighbourhood in Corollary~\ref{cor:growing} does not
rule out matching the entire population by longer paths. We describe
all components and give the order of the diameter of the largest
one. Call $d(\rho)$ the \emph{size} of a cuspidal label, to
distinguish it from the ordinary character degree.

\begin{lemma}\label{lem:colour-count}
There is one size-one label of each scalar character $\xi\in\Lambda$.
There is at least one size-two label of each $\xi$, and at least two
unless $p\in\{2,3\}$ and $\xi=1$. In every size $d\ge3$ there
are at least two labels of each $\xi$.
\end{lemma}
\begin{proof}
Let $c_d(\xi)$ count the labels. In the rational group ring of
$\Lambda$, write $[\xi]$ for a basis element and put
$e=(p-1)^{-1}\sum_{\xi}[\xi]$. Counting multisets with their
scalar character, Proposition~\ref{prop:two-labels} gives
\[
 \prod_{d,\xi}(1-[\xi]z^d)^{-c_d(\xi)}
    =(1-e)+e\frac{1-z}{1-pz}.
\]
Since $e^2=e$, the logarithmic derivative, multiplied by $z$,
gives in degree $d$
\[
 \sum_{j\mid d}j\sum_{\xi}c_j(\xi)[\xi^{d/j}]
       =\frac{p^d-1}{p-1}\sum_\xi[\xi].
\]
It follows that $c_1(\xi)=1$ and
$2c_2(\xi)=p+1-|\{\nu\in\Lambda:\nu^2=\xi\}|$, as required.
For $d\ge3$, bound all proper-divisor terms contributing to a
fixed coefficient by
$\sum_{j\le\lfloor d/2\rfloor}j c_j\le
  \sum_{j\le\lfloor d/2\rfloor}(p^j-1)$
using \eqref{eq:cuspidal-count}. Hence
\[
 d c_d(\xi)\ge
 1+\lfloor d/2\rfloor+
 \sum_{j=\lfloor d/2\rfloor+1}^{d-1}p^j\ge2d .
\]
\end{proof}

\begin{proposition}\label{prop:components}
For $n\ge3$, the isolated edges of $\mathcal G_n$ are as follows:
\begin{enumerate}[label=\textup{(\roman*)}]
\item one for each size-one label of scalar character $\xi$ with
$\xi^n=1$, represented upstairs by $n$ copies of the label;
\item if $p=2$ or $3$ and $n$ is even, one for the repeated
size-two label of trivial scalar character.
\end{enumerate}
All remaining vertices lie in one component, with equally many upper
and lower vertices. Its diameter is $\Theta(\log n)$ as $n\to\infty$.
Consequently the full populations admit a bijection pairing vertices
at distances $O(\log n)$.
\end{proposition}
\begin{proof}
By Corollary~\ref{cor:scalar-bins}, two upper multisets are joined
through a common lower vertex precisely when they can fill squarefree
bins with the same ordered sizes and the same scalar product in each
bin. We shall use simultaneous replacements in disjoint bins. A
single label can always be replaced by another of the same size and
scalar character through a bin containing that one label.

A repeated size-one label can fill only size-one bins, with their
scalar characters forced. The reverse assignment is unique.
At $p=2,3$, a squarefree size-two bin of trivial scalar character
contains the unique size-two label of that character: two distinct
size-one characters cannot multiply to one since $|\Lambda|\le2$.
This proves that the displayed edges are isolated.

We connect every other upper multiset to a single size-$n$ label.
First pair as many distinct size-one labels as possible and replace
each pair by a label of size two and the same scalar product. Any
remaining size-one labels are identical. Next pair as many size-two
labels as possible, allowing either member to be replaced by a label
of the same size and scalar character: if two identical labels have
an alternative label of their type, they can be made distinct.
Make all necessary replacements through separate one-label bins, then
merge each distinct pair into a size-four label of the required
scalar product. The unpaired size-two labels are identical if there
is more than one, for otherwise one more pair would be possible.
Finally pair the remaining size-one and size-two labels as far as
possible, merging each pair into one size-three label. These
operations take a bounded number of edges. All remaining labels of
size below three are copies of a single label $x$. There is a label
of size at least three unless the starting vertex belonged to an
isolated edge: if several size-two labels were left unpaired, their
type had no alternative; a single label of size at most two cannot
account for $n\ge3$.

Pair as many larger labels with one $x$ each as possible. In a
paired bin of total size $h<6$, replace both by a single size-$h$
label of the same scalar character. When $h\ge6$, replace them by
labels of sizes $3,h-3$, choosing scalar characters with the required
product and using distinct labels if the two sizes and characters
agree. Lemma~\ref{lem:colour-count} permits each choice. If any
copies of $x$ remain after a round, every larger label was paired.
Within three such rounds each larger label present at their start
has produced at least two, since its size was at least three and
increased until the split. There can be at most $n/3$ larger labels,
so all small labels disappear after $O(\log n)$ rounds.

Pair the remaining labels arbitrarily. First use separate one-label
bins to replace one of two identical partners by a different label
of its size and scalar character. Then merge each pair into a single
label of its total size and scalar product, keeping a possible
unpaired label. Each stage takes at most four edges and replaces
the number of labels by half that number rounded up. After
$O(\log n)$ edges only one label remains. It has trivial scalar
character and is adjacent to the same lower vertex $(n;1)$.
Every lower vertex has an upper neighbour by choosing one label
of the specified size and scalar character in each bin. This proves
connectivity and the diameter upper bound for the remaining component.

To see that its diameter is not bounded more sharply in order, let
$a$ be the trivial size-one label and put $w(S)=n-m_a(S)$. In
any decomposition of $S$, the total size outside bins consisting
only of $a$ is at most $2w(S)$: each other bin accounts for at
least one unit of non-$a$ size and contains at most one $a$.
A size-one bin of trivial scalar character must remain $\{a\}$.
Thus $w(S')\le2w(S)$ along a two-edge path from $S$ to $S'$.
The multiset of $n-2$ copies of $a$ and one trivial-scalar
size-two label has $w=2$, whereas a single trivial-scalar size-$n$
label has $w=n$. These upper vertices lie in the same component,
so their distance is at least $2\log_2(n/2)$.

The full populations have equal size, and each isolated edge accounts
for one vertex on each side. The remaining component is balanced;
any bijection within it, together with the forced pairs on the
isolated edges, proves the final assertion. The diameter lower bound
concerns particular vertices, not the optimal maximum distance for
a bijection.
\end{proof}

There is also a lower bound on matching distance itself. Unlike the
diameter bound, it is witnessed by a set of lower vertices that must
have distinct upper partners. Let $r_p(n)$ be the least possible
maximum distance in a bijection of the two populations.
Proposition~\ref{prop:components} shows that it is finite; since the
graph is bipartite, it is odd.

\begin{corollary}\label{cor:bottleneck}
For every prime $p$ and $n\ge3$,
\[
 r_p(n)\ \ge\ 2\left\lceil\log_2\bigl(1+\log_p n\bigr)
                                 \right\rceil-1.
\]
In particular, for fixed $p$ the optimal maximum distance is at least of
order $\log\log n$.
\end{corollary}
\begin{proof}
For $1\le k\le n/2$, consider the $\binom{n-k}{k}$ lower vertices
with $k$ parts of size two and $n-2k$ parts of size one in any order,
and trivial scalar character in every part. In an adjacent upper
multiset the singleton bins must all be $\{a\}$, with $a$ the
trivial size-one label. No size-two bin contains $a$: a second
size-one label of the required scalar character would also be $a$,
violating squarefreeness. Thus every adjacent multiset has
$w=n-m_a=2k$.

By the two-step inequality $w(S')\le2w(S)$ in the preceding proof,
all upper vertices within distance $2t+1$ of this family have
$w\le W=\min(n,2^{t+1}k)$. Deleting $n-W$ copies of $a$ gives a
bijection between upper multisets with $w\le W$ and trivial-scalar
multisets of total size $W$. By Proposition~\ref{prop:two-labels}
their number is $p^{W-1}$. One of them, $a^n$ before deletion,
is on an isolated edge and is not reachable from the chosen family.
Thus the family has at most $p^{W-1}-1$ potential partners.

For $k=1$, a full bijection at radius $2t+1$ therefore requires
$n-1\le p^{W-1}-1$, so $2^{t+1}\ge1+\log_p n$ as claimed.
\end{proof}

The same count bounds the number left unmatched, without claiming a
positive proportion. If $p$ is fixed and $2^t=o(\log n)$, put
$k=\lfloor\sqrt n\rfloor$. Then
$\binom{n-k}{k}\ge((n-k)/k)^k$
has logarithm at least $(\tfrac12+o(1))\sqrt n\log n$, while
the logarithm of its neighbourhood size is $o(\sqrt n\log n)$.
Every matching by paths of length at most $2t+1$ therefore misses
at least $\exp((\tfrac12+o(1))\sqrt n\log n)$ lower vertices.
This is an absolute count, distinct from the density statement of
Corollary~\ref{cor:growing}.

%% file: typical.tex
\section{The distance of almost all transported mass}\label{sec:typical}

The maximum distance in a bijection and the distance of a typical
pair have different orders. The following result uses the same
constant for all nonnegative transports with the specified marginals.
In particular, it applies to the pairs in \emph{every} bijection, not
just an optimally chosen one.

\begin{theorem}\label{thm:bulk}
Fix a prime $p$. There are constants $C,c>0$, depending only on
$p$, such that, for the
arrays $w_n$ of Corollary~\ref{cor:transport},
\[
 \sup_{w_n}\frac{1}{M_n}
   \sum_{\substack{\chi,\psi:\,
          |\dist_{\mathcal G_n}(\chi,\psi)-2\log^* n|>C}}
      w_n(\chi,\psi)\ =\ O_p\!\left(\exp\{-cn/\log n\}\right).
\]
Pairs in different components are included in the sum.
\end{theorem}

\begin{proof}
Write $q=(p-1)/p$. In a uniformly chosen lower label, each of the
$n-1$ positions independently begins a new part with probability
$q$: a specified set of $k-1$ cuts admits $(p-1)^{k-1}$ choices of
scalar characters. Thus the number of parts has law
$1+\mathrm{Bin}(n-1,q)$.

Put $\ell=\lceil 3\log_p n\rceil$. The fraction of upper labels
with $b(S)>n/(3\ell)$ is $O_p(\exp(-c_p n/\log n))$.
Indeed fix $1<t<p$ and put $r=(1-1/n)/p$ for $n\ge2$. With all scalar
characters allowed, the weighted count is the coefficient of $z^n$
in $\prod_d(1-t z^d)^{-c_d}$. Positivity, $c_d\le p^d/d$ and
$tr\le t/p<1$ give
\[
 \log\prod_d(1-t r^d)^{-c_d}
 \le t\sum_d c_d r^d+O_{p,t}\left(\sum_d c_d r^{2d}\right)
 \le t\log n+O_{p,t}(1).
\]
The coefficient is at most $r^{-n}$ times the product. Divide by
$p^{n-1}$, the trivial-scalar population (using all weighted labels
is an upper bound), to get $\mathbb E[t^{b(S)}]\ll_{p,t} n^t$.
The asserted tail follows from Markov's inequality.

For the lower distance bound start at any upper label with
$b(S)\le n/(3\ell)$. After $s$ two-edge steps, the induction in
the proof of Corollary~\ref{cor:growing}, now starting with
$n/b(S)\ge (\log n)^{1/2}$, gives
$n/b\ge(\log^{(s+1)}n)^{1/2}$ whenever the final square root
exceeds its fixed threshold. Take $s=\log^*n-K-1$ for a fixed
large integer $K$. Since $\log^{(\log^* n-1)}n>1$, that square
root exceeds $(\exp^{(K-1)}(1))^{1/2}$. Choose $K$ so the induction
applies and every lower label reached within $2s+1$ steps has at
most $qn/2$ parts. By the binomial law that fraction is
$O_p(\exp(-c_p n))$. The two marginals bound the mass within
this distance by the sum of the upper and lower exceptions.
This uses a small fraction, not the stronger absolute
neighbourhood estimate of Corollary~\ref{cor:growing}.

For the other tail put $h=(n;1)$, the lower label with a single part.
We use Corollary~\ref{cor:scalar-bins}: replacing each squarefree bin
of an upper multiset by a squarefree bin of the same size and scalar
product costs at most two edges. We call this one move. Every
squarefree upper multiset is adjacent to $h$. From the divisor
identity in Lemma~\ref{lem:colour-count}, uniformly in the scalar
character $\xi$ and for all sufficiently large $d$,
\[
 c_d(\xi)\ \ge \frac{p^{d-1}-\sum_{j\le d/2}(p^j-1)}{d}
 \ \ge\ \frac{p^{d-1}}{2d}.
\]
We will use this abundance within each prescribed scalar character.

Consider one of the good upper multisets, with $m=b(S)\le
n/(3\ell)$. For sufficiently large $n$, each size at least
$\ell$ admits more than $2n$ labels of every scalar character.
In the first move split each factor of size $D\ge2\ell$ in its
own bin into $\lfloor D/\ell\rfloor-1$ trivial-scalar helpers of
size $\ell$ and a remainder of size in $[\ell,2\ell)$ with the
original scalar character. Choose \emph{all} the new labels
distinct and different from the original labels. This includes
the case of a remainder of size $\ell$. Leave the smaller factors
in singleton bins. The number of helpers is at least $n/\ell-2m\ge
m$: a large factor contributes at least $D/\ell-2$, and for a small
one this lower bound is nonpositive. In the next move pair each
unsplit small factor with its own helper and merge them into a
single label of their combined size and scalar product. All these
sizes exceed $\ell$, so the merged labels can be chosen pairwise
distinct and different from every unpaired label. The resulting
multiset is squarefree, giving distance at most five to $h$.

It remains to bound the distance from typical lower vertices to $h$.
Choose $0<a<c<\min(1,\log p)$ and a fixed $d_0$ large enough that,
for all $d\ge d_0$, $b_d=\lfloor\exp(cd)\rfloor\ge2$ and
\[
  \min_{e\ge d,\,\xi} c_e(\xi)\ge 2b_d,\qquad
  a d b_d\ge \exp(a d),\qquad a d_0\ge1.
\]
In disjoint intervals of $d_0+1$ possible cut positions, prescribe a
cut, then $d_0-1$ noncuts, then a cut. These independent events have
the fixed positive probability $q^2(1-q)^{d_0-1}$. A binomial tail bound
shows that all but an $O_p(\exp(-c_p n))$ fraction of lower vertices have
at least $\delta_p n$ parts of size $d_0$, for some $\delta_p>0$.
Fill each part with one factor of its required size and scalar
character. A factor of size at least $d_0$ can absorb one of size
less than $d_0$ in a move, since the two are distinct. Using the
large factors in parallel, at most $\lceil1/\delta_p\rceil$ moves
suffice to leave only factors of size at least $d_0$.

Plan successive batches using only sizes and scalar characters. At a
level with minimum size at least $d$, stop with one batch if there
are at most $2b_d$ factors. Otherwise divide the factors into batches
with between $b_d$ and $2b_d-1$ members: start with batches of $b_d$
and put the remainder into one of them. Each batch merges into one
factor of its total size and scalar product. The next lower bound for
the minimum size is $d b_d$. In $j$ nonterminal levels, $a$ times
this lower bound is at least $\exp^{(j)}(1)$. Hence there are fewer
than $\log^* n$ nonterminal levels, since $a<1$ and total size is $n$.

To realize this plan, one initial move through singleton bins suffices
to assign pairwise distinct labels within each first batch, using
the bound $2b_d$ in each scalar character and size. At each subsequent
level choose the newly merged labels distinct within their
\emph{next} planned batch. The choices in different batches at that
next level are independent, and its label bound now applies with the
larger minimum size. Thus one move per nonterminal level suffices;
no additional relabelling level is needed between mergers. The
terminal batch is already squarefree, hence adjacent to $h$.
Including the initial edge from the given lower vertex, this proves
that the good lower vertices have distance at most
$2\log^* n+O_p(1)$ from $h$.

For every pair of good endpoints the same bound now follows by
joining their paths through $h$. The sum of the two exceptional
proportions bounds the mass of all other pairs after normalization,
regardless of the coupling. Combining this with the first tail proves
the theorem.
\end{proof}

The constant in Theorem~\ref{thm:bulk} is independent of $n$ but is
not optimized. The theorem does not give paths of this length for
\emph{all} pairs in a bijection:
Corollary~\ref{cor:bottleneck} forces larger distances among the
exceptional pairs.

%% file: matching.tex
\section{The optimal maximum distance}\label{sec:matching}

Typical transport, the best possible worst pair, and the diameter
of the nontrivial component have three distinct scales.

\input{speeds}

\begin{theorem}\label{thm:optimal}
For each fixed prime $p$, the least possible maximum distance of
a full bijection satisfies
\[
 r_p(n)=\frac{2}{\log\lambda_p}\log\log n +2\log^* n+ O_p(1)
 \qquad (n\to\infty).
\]
\end{theorem}

\begin{proof}
For the lower bound take the $n-1$ ordered lower labels with one
trivial double part and otherwise trivial singletons, as in
Corollary~\ref{cor:bottleneck}. Their upper neighbours have nonanchor
size two relative to the trivial line. After $t$ further upper
moves Lemma~\ref{lem:localrates} bounds this size by $C_p\lambda_p^t$.
We count the possible resulting multisets more sharply than by
using their total size alone. The many large labels that would permit
independent choices cannot all be assembled in one last move.

Let $H_M(S)$ denote the total size of labels of size $>M$ in an
upper multiset $S$. Fix $M_0\ge3$, put
$D(M)=1+\sum_{d\le M}d c_d$, and choose integer thresholds
$M_{j+1}=(j+2)^2D(M_j)$. In a move $S\leadsto S'$ any bin
producing an output of size $>M_{j+1}$ has total size above this
threshold. Its inputs of size $\le M_j$ contribute less than
$D(M_j)$ by squarefreeness, including the possible single anchor.
Thus
\[
 H_{M_{j+1}}(S')\le
 (1-(j+2)^{-2})^{-1}H_{M_j}(S).
\]
The product of these factors over all $j\ge0$ is finite. Since
$c_d\le p^d/d$ and $M_j\ge j+3$, there is a constant $A_p\ge1$
with $A_p M_{j+1}\le\exp(A_p M_j)$ for every $j$ (enlarge $M_0$
if needed). For $t$ large set $s=\log^*t-K_p$, where the fixed
integer $K_p$ is sufficiently large that $0\le s\le t$ and
$M_s\le \log t$. Indeed $A_p M_s\le\exp^{(s)}(A_p M_0)$; choose
$K_p$ with $A_p M_0\le\exp^{(K_p-2)}(1)$ and recall
$t>\exp^{(\log^*t-1)}(1)$.

After $t$ moves the total size above $M_s$ is at most
$C'_p\lambda_p^{t-s}$: apply the displayed inequality over the last
$s$ moves, using the total nonanchor bound after $t-s$ moves.
This also works for shorter paths by allowing a multiset to stay
unchanged in a move. The high labels therefore admit at most
$\exp(O_p(\lambda_p^{t-s}))$ multisets by
Proposition~\ref{prop:two-labels}, disregarding the scalar condition.
There are only $O_p(p^{M_s})=t^{O_p(1)}$ low label types. Once
anchors are deleted, each multiplicity is $O_p(\lambda_p^t)$, so
the logarithm of the number of low multisets is polynomially
bounded in $t$, and hence is $O_p(\lambda_p^{t-s})$. Restoring
the known total size $n$ fixes the deleted anchor multiplicity.
The combined neighbourhood consequently has logarithmic size
$O_p(\lambda_p^{t-\log^*t})$. To cover the $n-1$ lower labels
requires
\[
 t\ \ge\ (\log\log n)/\log\lambda_p +\log^*t-O_p(1).
\]
In particular $t\ge c_p\log\log n$ for large $n$, so
$\log^*t\ge\log^*n-O_p(1)$. The radius counts $2t+1$ edges.

For the upper bound write $h=(n;1)$
and count an upper-to-upper replacement through a common lower label
as one move (two edges). Squarefreeness is required within each bin,
not across different bins. In particular, copies set aside in
separate singleton bins need not constrain any other replacements.

Call each size-one label an \emph{anchor}, and also the trivial-scalar
size-two label if $p=2,3$. For an anchor $x$ of size $a$, its symbol
$(a,\xi_x)$ has a unique squarefree filling, namely $\{x\}$, by the
proof of Proposition~\ref{prop:components}. If $m$ is the number of copies of $x$ upstairs or the number
of parts of symbol $(a,\xi_x)$ downstairs, its \emph{deficit} is
$w=n-am$.
Remove the isolated edges (deficit zero). Set $\tau=n/\log^* n$.
Call a remaining vertex exceptional if some anchor has deficit
$w<\tau$, and ordinary otherwise. For large $n$ such an anchor is
unique since $\tau<n/2$. All constants below may depend on $p$.

We first describe three routing operations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Fragmenting.} Choose a constant $B\ge6$ so large that
for $e>B$, $L=\lceil3\log_p e\rceil$ satisfies $3\le L$,
$2L\le\sqrt e$, and $c_j(\xi)>2e$ for every $L\le j<2L$
and every $\xi$. This is possible by the colour bound in the proof
of Theorem~\ref{thm:bulk}. A single size-$e$ label can be replaced
by $\lfloor e/L\rfloor-1$ distinct trivial-scalar labels of size
$L$ and one further label, of size in $[L,2L)$, carrying the
required scalar. Perform such splits in parallel for every chosen
label of size $>B$. After $O_p(\log^* n)$ moves their descendants have sizes at most
$B$. Indeed the next maximum, when above $B$, is at most $C_p\log e$.
Choose $A$ with $C_p(1+\log A)\le A$ and enlarge $B$ to exceed
$A$. As long as $\log^{(j)} n\ge1$, induction bounds the maximum
after $j$ rounds by $\max(B,A\log^{(j)}n)$. One additional bounded
number of rounds after the last such iterate suffices. No new anchor is created.

\item \emph{Collecting.} Any nonempty set of designated labels
of sizes at least three can be collected into \emph{any} one label
of their total size and scalar product, in $O_p(\log^* n)$ moves
while leaving all other labels in singleton bins. Choose $d_0>3$
as in the tower batching in Theorem~\ref{thm:bulk}.
First group the designated labels in batches of between
$K=\lceil d_0/3\rceil$ and $2K-1$ members, or just one batch if
there are fewer than $K$. Successively merge pairs in each batch
in parallel across batches: a separate relabelling move first makes
two identical partners distinct, which Lemma~\ref{lem:colour-count}
allows. This costs only $O_p(1)$ moves and either finishes or
leaves all sizes at least $d_0$. Use the batches of Theorem~\ref{thm:bulk} on these designated
labels: with all sizes at least $d$, a nonterminal batch has between
$b_d$ and $2b_d-1$ members. The new minimum is at least $d b_d$.
As in that theorem, preplan the batches by size and colour, making
their inputs distinct by one initial relabelling and by the preceding
level's choices thereafter. There are fewer than $\log^* n$
nonterminal levels, one move per level. Merge the terminal batch
to the desired single label. Thus collection uses at most
$\log^* n+O_p(1)$ moves, with coefficient one.

\item \emph{Absorbing anchors.} Call designated nonanchor labels
of size at least three active. Pair as many active labels as desired
with one copy of an anchor $x$ each, and use the size-$3,h-3$ split
from Proposition~\ref{prop:components} when their total size is
$h\ge6$, otherwise keeping one size-$h$ label. When the input active
sizes are at most $B$, the output active sizes are still at most $B$.
If every active label receives an anchor for three consecutive moves,
the active count at least doubles.
\end{enumerate}

Every ordinary upper vertex reaches $h$ within $O_p(\log^* n)$
edges. Use the bounded-cost small-label preprocessing in the proof
of Proposition~\ref{prop:components}: only copies of one anchor, or
at most one nonanchor label of size below three, can then remain
beside the active labels. In the latter case absorb that single
label into one active label. A size-one anchor cannot be created in
the preprocessing, nor can the unique trivial-scalar size-two
anchor at $p=2,3$ be created from two distinct size-one labels;
the size-two relabellings likewise cannot create one. Consequently
the total active size is at least $\tau$ if an anchor remains, and
is $n$ otherwise. Fragmenting leaves at least $\tau/B$ active
labels. Use (iii) on as many pairs as possible; within
$O(1+\log(n/\tau))=O(1+\log(\log^* n))$ moves all anchors are consumed,
since otherwise the doubling would give more than $n/3$ active
labels. Collect the result and pass to $h$. Each ordinary lower
vertex is adjacent to an ordinary upper vertex: filling every
part with one label preserves the multiplicities of all anchor
symbols. This proves the same distance bound downstairs.

It remains to match the exceptional vertices without having to
bring each of them to $h$. First construct an injection from the
exceptional upper vertices to lower vertices. Fix an upper vertex
of deficit $w$ at $x$ and put $N=(n-w)/a$. Set its $N$ copies
of $x$ aside. Fragment its remaining size $w$ into $r$ bounded
labels, so that $w/B\le r\le w$. No remaining label has the
anchor symbol. With those $r$ singleton bins in any one fixed
order, intersperse the $N$ anchor bins in all possible ways. This
gives distinct lower endpoints, each within $O_p(\log^* n)$ edges.
There are at least
\[
 \binom{N+r}{r}\ge(N/r)^r\ge (n/(4w))^{w/B}.
\]
In contrast, the total number of exceptional upper vertices of
deficit at most $w$, over all anchor types, is at most $C_p p^w$:
delete their anchor copies and count all upper multisets of size
at most $w$, even without the scalar condition, by
Proposition~\ref{prop:two-labels}. Since $n/w>\log^* n\to\infty$, the
number of endpoints exceeds this bound uniformly for $1\le w<\tau$
and all sufficiently large $n$. Choosing one unused endpoint for
each vertex in order of increasing deficit gives the injection.

In the opposite direction order exceptional lower vertices by their
number $r$ of nonanchor bins, not by their deficit. Across all
deficits and all anchor types, the number with at most $r$ such
bins is at most $(C'_p n/r)^{2r}$. Indeed, for $1\le m\le r$
there are at most $\binom{n}{m}$ ordered lists of $m$ positive
sizes of sum at most $n$ (choose their successive partial sums).
Each has at most $(p-1)^m$ colour assignments. The anchor
multiplicity is determined by the total size, and the placements
of the other bins number at most $\binom{N+m}{m}\le(en/m)^m$
since $N+m\le n$. Use $\binom{n}{m}\le(en/m)^m$, the monotonicity
of $(Cn/m)^m$ for $m\le n$, $C\ge e$, and absorb the sum and
the finitely many anchor types into $C'_p$.

For a lower vertex with $r$ such bins and deficit $w$, fill every
part with one label. From each of the $r$ residual labels produce
one seed; large residual labels need \emph{not} first be fragmented.
For a line anchor use the seed of Lemma~\ref{lem:localrates};
for a size-two anchor use a size-one seed of any colour. Repeatedly
merge the given label with a reserved anchor until its size
exceeds the desired seed size by at least three. At most a constant
number of parallel moves suffice. The first pair is distinct, and
after one merger the new size exceeds the anchor size. Split off
the seed in its required colour and leave one label of size at
least three to carry the remaining scalar. Leave these remainders
alone in singleton bins. Their total size is $O_p(w)$, including
the $O_p(r)$ size used from the anchor reserve.

Grow the seeds in parallel, using one reserve anchor per growing
label in each move. For a line anchor Lemma~\ref{lem:localrates}
gives total cost multiplied by $\lambda_p$ per move. In the other
case $a=2$, $p=2$ or $3$; use the size rules
$1\mapsto3$, $3\mapsto1+4$, $4\mapsto3+3$, assigning colours
with the required product. Even the last pair may be chosen
distinct for all products by Lemma~\ref{lem:colour-count}.
Costs $1,\sqrt3,2$ in sizes $1,3,4$ are multiplied by
$\sqrt3>\lambda_p$ at every move.

Stop when the total size of the growing labels first reaches
$W_0=A_p(r+1)\log(en/r)$, with fixed $A_p$ large. Before stopping,
there is enough reserve to serve every growing label: the
set-aside remainders cost $O_p(w)$ and
$W_0=o(n)$ uniformly since $r\le w<n/\log^* n$. In one move total
growing size increases by at most a factor $1+a\le3$. Since costs
are uniformly comparable to size and there are $r$
initial seeds, at most
\[
 \frac{\log\log(en/r)}{\log\lambda_p}+O_p(1)
\]
growth moves are needed. Bring any resulting size-one or size-two
nonanchor label to size at least three by at most two further
parallel anchor mergers, still using $o(n)$ total size. Collect
all nonanchor labels, including the remainders, into one label
of their total size $W\ge W_0$ and fixed scalar product $\eta$.
Each choice gives a different upper endpoint, and at least
\[
 c_W(\eta)\ge p^{W-1}/(2W)>(C'_pn/r)^{2r}
\]
choices are available for large $n$ by taking $A_p$ sufficiently
large. The factor $2pW$ costs only $O_p(\log n)$ in the logarithm,
which is absorbed since $r\log(en/r)\ge\log(en)$. Each growth or
collection move costs two edges. Including the bounded preparation
and the initial edge, the path length is at most
\[
 (2/\log\lambda_p)\log\log n+2\log^* n+O_p(1).
\]
Selecting an unused endpoint in order of increasing $r$ gives
the opposite injection.

Both injections stay in the nontrivial component. Direct their
chosen pairs from domain to image. In the resulting finite directed
bipartite graph every vertex has indegree and outdegree at most one;
every exceptional vertex has outdegree one. Match alternately along
each directed path starting at its source, and alternately on each
cycle (including a directed two-cycle). Only an ordinary terminal
vertex can remain unmatched on a path. The remaining unmatched
vertices are therefore ordinary and equally numerous on the two
sides. Pair them arbitrarily, using the paths through $h$. Together
with the direct isolated pairs this proves the upper bound.
\end{proof}

%% file: speeds.tex
For each prime $p$ define $\lambda_p$ by
\[
\begin{array}{c|cccc}
p & 2 & 3 & 5 & p\ge7\\ \hline
\lambda_p & x^3=x+1 & x^2=x+1 & x^3=x^2+x+1 & 2
\end{array}
\]
where an equation denotes its unique root greater than one. The
following local calculation explains the prime dependence. In a
squarefree bin one can use the same anchor at most once. For a
size-one anchor of scalar $\eta$, use normalized scalar characters
$\xi\eta^{-d}$ in size $d$. The anchor then has trivial normalized
character. Products of the normalized characters agree across a
replacement precisely when the actual products do, since the total
size is unchanged.

\begin{lemma}\label{lem:localrates}
Fix a size-one anchor. Assign it cost zero. There are positive costs
on all other labels, comparable to their sizes with constants depending
only on $p$, such that every single move increases the sum of costs
by at most a factor $\lambda_p$. There is a nonanchor seed of size
one or two and a rule using one reserved anchor per growing label
that multiplies the total cost by exactly $\lambda_p$ at each move.
\end{lemma}
\begin{proof}
Write $\lambda=\lambda_p$. All line characters below are normalized.
For any input bin write $D$ for its nonanchor size. Its output size
is at most $D+1$, and if $D=0$ it cannot produce a nonanchor label.

At $p=2$ give labels of sizes $2,3,4$ costs
$5/\lambda^3,5/\lambda^2,5/\lambda$, respectively, and size $d\ge5$
cost $d$. Only the unique size-two label has a positive excess over
its size, of less than $1/4$. Every cost is at least
$5/(4\lambda)$ times nonanchor size (use $1.32<\lambda<4/3$).
For $D\ge5$ the output cost is at most $D+1+1/4\le5D/4$.
For $D=2,3,4$ the input consists of a single nonanchor label,
since two size-two labels cannot occupy the same bin. The largest
possible output costs are, respectively, $5/\lambda^2$,
$5/\lambda$, and $5=5/\lambda^3+5/\lambda^2$. With one anchor
per label the replacements $2\mapsto3$, $3\mapsto4$,
$4\mapsto 2+3$ attain them. Use a size-two seed.

At $p=3$ let $b$ denote the nontrivial line. Give it cost $2/\lambda$
and all labels of size at least two their size. For $D\ge2$ the
output costs at most $D+2/\lambda\le\lambda D$ since at most one
$b$ occurs. At $D=1$ the greatest output cost is $2$. Begin with
$b$; replace each $b$ with a size-two label of its colour, and each
size-two label of colour $u$ with $b$ and a size-two label of
colour $ub$. Each such replacement uses an anchor and attains the
factor $\lambda$.

At $p=5$ call the two lines of order four $A,A^{-1}$ and the order-two
line $B$. Give them costs $1,1,\lambda-1$, respectively, and every
size $d\ge2$ cost $cd$, $c=\lambda(\lambda-1)/2$. Each cost
is at least $c$ times nonanchor size ($1.83<\lambda<1.84$).
For $D\ge2$ each of the three special lines occurs at most once,
so the output costs at most
$cD+\lambda+1-2c\le\lambda cD$, using $2c\lambda=\lambda+1$.
At $D=1$ an order-four line can produce its inverse and $B$,
or a size-two label, with maximum cost $\lambda$. A line $B$
cannot produce two distinct nonanchor lines of product $B$;
the maximum is $2c$. Start with $A$ and, always supplying an
anchor, use the order-four replacement just described, $B\mapsto$
a size-two label of colour $B$, and that label $\mapsto A+A^{-1}+B$.
All these outputs realize the cost factor.

For $p\ge7$ take cost equal to nonanchor size. From any nontrivial
line $b$ choose $u$ outside $\{1,b\}$ and outside the at most
two solutions of $u^2=b$. Then $u$ and $b/u$ are distinct
nontrivial lines. Replacing $b$ together with an anchor by these
two lines doubles the cost. This reaches the universal $D+1\le2D$
bound in parallel starting from any nontrivial line.
All size-two and higher labels used with a prescribed colour exist by
Lemma~\ref{lem:colour-count}.
\end{proof}

%% file: comparisons.tex
\section{Ordinary multiplicities and signed restriction congruences}
\label{sec:comparison}

Two changes to the definition of an edge would give different
questions. Reducing multiplicities modulo \(p\) can remove an actual
ordinary constituent. Passing to a signed congruence modulo induced
characters can match characters that are not constituents at all.
We treat these issues separately.

\subsection{A small obstruction at rank four}

At $p=2$ there is no torus quotient, so the squarefree-decomposition
formula gives the actual matrix, not just a necessary condition for
an extension of a unipotent weight to occur. For $n=4$ the counts
of cuspidals in degrees $1,2,3,4$ are $1,1,2,3$. The following table
lists the neighbours of each upper type: strings in the last column
are compositions, not partitions, and the middle column counts
distinct upper vertices with that row. Digits in the first column
give the degrees of the factors, with equal-degree cuspidals counted
as separate labels when available.
\[
\begin{array}{c|c|l}
 \text{factor degrees}&\text{rows}&\text{neighbours (all multiplicities one)}\\ \hline
 1+1+1+1 & 1 &1111\\
 2+2     & 1 &22\\
 1+1+2   & 1 &112,\ 121,\ 211,\ 13,\ 31\\
 1+3     & 2 &13,\ 31,\ 4\\
 4       & 3 &4
\end{array}
\]
For instance the two identical factors of degree one in the third
row cannot be assigned to the same part. The three cuspidal upper
vertices in the last row have just one lower neighbour; a matching
therefore uses at most six of the eight vertices on either side.
This bound is attained: in order down the table choose endpoints
$1111,22,112$, then $13,31$ for the two fourth-row vertices, and
$4$ for one of the last three. This finite calculation is independent
of the limits in Theorem~\ref{thm:main}.

\subsection{A positive edge of multiplicity divisible by the prime}

For \(p=2\) and \(n=6\), there are two distinct cuspidal
characters \(\rho,\tau\) of \(\GL_3(2)\), since
\eqref{eq:cuspidal-count} gives \(c_3=(2^3-2)/3=2\).
Take \(S=\{\rho,\tau\}\). For the composition \((3,3)\),
there are two ordered squarefree decompositions, namely
\((\{\rho\},\{\tau\})\) and
\((\{\tau\},\{\rho\})\). Thus the corresponding linear
character of \(U_6\) has multiplicity two in
\(\Res_{U_6}\alpha_S\).

Here \(T/Z=1\), so \(N_6=U_6\), and this is itself an
ordinary restriction multiplicity between vertices of
\(\mathcal G_6\). It is positive although divisible by
the defining prime. The graph in Theorem~\ref{thm:main}
keeps this edge. A computation that discarded it modulo
two would describe a different graph.

More generally, for any prime $p$, the proof of
Lemma~\ref{lem:colour-count} shows that for large enough $d$
there are at least $p$ distinct size-$d$ labels of trivial scalar
character. Take one copy of each of $p$ such labels and the lower
vertex of type $(d,(p-1)d)$ with both scalar characters trivial.
Corollary~\ref{cor:scalar-bins} gives multiplicity exactly $p$:
one chooses which label goes into the first bin, and the second
bin is then forced.

\subsection{Evseev's congruence in this family}

For \(G=G_n\), \(D=D_n\) and \(N=N_n\), put
\[
 \mathcal S=\{Q\le D:Q\le gDg^{-1}\text{ for some }g\notin N\}.
\]
Let \(I(N,D,\mathcal S)\) be the subgroup of
\(\Z\Irr(N)\) generated by \(\Ind_L^N\theta\), where
\(\theta\in\Z\Irr(L)\), \(L\cap D\) is a Sylow
\(p\)-subgroup of \(L\), and \(L\cap D\in\mathcal S\).
Evseev's property (IRC-Syl) asks for a signed bijection
\(F:\pm\Irr_{p'}(G)\to\pm\Irr_{p'}(N)\) satisfying
\begin{equation}\label{eq:evseev}
 F(\chi)-\Res_N^G\chi\in I(N,D,\mathcal S).
\end{equation}
His Theorem~5.1 proves this property for split groups of
Lie type at good defining primes under a cyclic
cohomology hypothesis on the center~\cite{Evseev}.
The adjoint group of type \(A\) has trivial center and
every prime is good, so the result applies here.

The relevant description of the error subgroup is also
explicit: \cite[Proposition~5.6]{Evseev} identifies it
with the virtual characters vanishing on elements whose
\(p\)-part is regular unipotent. This explains how little
the congruence requires of an unsigned bijection in the
present family.

\begin{proposition}\label{prop:any-bijection}
Every bijection \(f:\mathcal A_n\to\mathcal B_n\) can
be signed to satisfy \eqref{eq:evseev}.
\end{proposition}

\begin{proof}
Let \(u\in D\) be regular unipotent. By
Proposition~\ref{prop:two-labels}, every upper character
\(\chi\) has \(\chi(u)=\pm1\). For a lower character
\(\psi\) of type with \(k\) pieces,
Proposition~\ref{prop:lower} gives its restriction to
\(U\) as the sum of the linear characters with that
zero pattern. At a regular unipotent all first-superdiagonal
entries are nonzero. Each of the \(n-k\) nonzero
coefficient positions therefore contributes
\[
 \sum_{a\in\F_p^\times}\vartheta(a u_{i,i+1})=-1.
\]
The coefficient choices are independent, whence
\(\psi(u)=(-1)^{n-k}\).

The centralizer of \(u\) in \(G\) is a \(p\)-group.
Indeed a lift centralizing its image cannot conjugate
\(u\) to a nontrivial scalar multiple, by eigenvalues;
the polynomial centralizer in \(H\), after quotienting
by scalars, has order \(p^{n-1}\). Thus an element
whose \(p\)-part is regular unipotent has trivial
\(p'\)-part. Moreover all regular unipotents in \(U\)
are conjugate under \(N\). They are conjugate in
\(H\), and their unique invariant complete flags
are both the standard flag, so a conjugating matrix
is upper triangular.

Set \(\varepsilon_\chi=\chi(u)/f(\chi)(u)\), which is
\(1\) or \(-1\). The virtual character
\(\varepsilon_\chi f(\chi)-\Res_N^G\chi\) vanishes
on the one class just described. Evseev's criterion
puts it in \(I(N,D,\mathcal S)\). Defining
\(F(\chi)=\varepsilon_\chi f(\chi)\) and
\(F(-\chi)=-F(\chi)\) gives a signed bijection and
proves the assertion.
\end{proof}

Thus the long-distance statement leaves this known signed
congruence intact. The latter allows virtual error terms,
whereas the graph records positive constituents and the
transport bound uses nonnegative mass. The proof provides
no obstruction to a signed correspondence or to equality
of the two character counts.

Corollary~\ref{cor:growing} allows distances $2t+1$ with
$\log^* n-t\to\infty$. This need not remain true for arbitrary
growing distances. Theorem~\ref{thm:bulk} determines the distance
for almost all mass up to a bounded additive term. In contrast, the
least possible maximum in a full bijection has doubly logarithmic
order with a prime-dependent leading constant
(Theorem~\ref{thm:optimal}). The theorem does not determine the
exact integer radius in each rank.